\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathpazo,microtype,booktabs,enumitem,tikz,fancyhdr}
\usetikzlibrary{calc,positioning}
\usepackage[hidelinks]{hyperref}
\definecolor{ink}{HTML}{174F56}
\definecolor{faint}{HTML}{E8F2F1}
\definecolor{rust}{HTML}{A33F27}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\del}{\partial}
\newcommand{\calC}{\mathcal C}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1}\enspace\ignorespaces}

\title{Eleven colours for the Earth--Moon problem}
\author{
Jan Volec\thanks{Department of Theoretical Computer Science, Faculty of Information Technology, Czech Technical University in Prague, Th\'akurova 9, Prague, 160 00, Czech Republic. E-mail: {\tt jan@ucw.cz}
Research of this author was supported by the grant 23-06815M of the Grant Agency of the Czech Republic.
}}
\date{\today}

\begin{document}
\maketitle
\begin{abstract}
We prove that the union of two planar graphs on the same vertex set is
eleven-colourable. More generally, a $K_9$-free graph of chromatic number
at least twelve has an induced subgraph on $n\ge2$ vertices with at least
$6n-8$ edges. We prove this by classifying critical list instances of small
potential. In a minimal counterexample, prescribing the same colour at two
suitable neighbours of a low vertex leaves a cut of size at most three
after the two neighbours are deleted. We compare these cuts for pairs
with a common member to control the neighbourhood of the low vertex.
\end{abstract}

\section{The colouring theorem}\label{intro}

All graphs are finite and simple. A graph is \emph{biplanar} if its edges
can be partitioned into two planar graphs. The drawings are independent.
Equivalently, the graph has thickness at most two. We write $\chi_2$ for
the maximum chromatic number of such a graph.

\paragraph{The Earth--Moon problem.}
In 1959 Ringel~\cite{Ringel} asked how many colours suffice for two
maps, one of the Earth and one of the Moon. Each country on Earth has
one colony on the Moon. A country and its colony must receive the same
colour, and a common border on either map requires distinct colours.
Identifying each country with its colony gives the two planar layers
above. For the history of the problem see Hutchinson~\cite{Hutchinson}
and Gethner~\cite{Gethner}.

The distinction between two maps and one is essential. In Heawood's
empire problem~\cite{Heawood}, each empire consists of at most $m$
regions of a single plane map. The bound of $6m$ colours is sharp for
every $m\ge2$~\cite{JacksonRingel84}. Thus for $m=2$ twelve colours can
be necessary if both regions may lie on the same map. Ringel's question
requires one region on each map. Jackson and Ringel~\cite{JacksonRingel00}
study further variants of this constraint.

Ringel decomposed $K_8$ into two planar graphs. Together with Heawood's
bound this gave $8\le\chi_2\le12$. No larger clique is possible. Battle,
Harary and Kodama~\cite{BHK} and independently Tutte~\cite{Tutte} proved that
$K_9$ is not biplanar. In 1973 Thom Sulanke showed that the join
$K_6\vee C_5$ is biplanar~\cite{BGS}. The clique and the cycle must use
disjoint palettes, so the join needs exactly $6+3=9$ colours.
Gardner~\cite{Gardner} published Sulanke's decomposition in 1980.
Gethner~\cite{Gethner} conjectured in 2018 that $\chi_2=11$.

\paragraph{The upper bound.}
For a vertex set $X$, let $e(X)$ count the edges it induces. Euler's
inequality applied in the two layers gives $e(X)\le6|X|-12$ for
$|X|\ge3$. Thus every nonempty induced subgraph has a vertex of degree
at most eleven, giving twelve colours by greedy colouring. We save one
colour by using the exclusion of $K_9$ together with a slightly weaker
edge bound.

Let $\calC$ consist of the $K_9$-free graphs satisfying
\begin{equation}\label{sparse}
 e(X)\le 6|X|-9 \qquad\text{for every }X\subseteq V(G)\text{ with }|X|\ge2.
\end{equation}

\begin{theorem}\label{goal}
Every graph in $\calC$ is eleven-colourable. In particular, $\chi_2\le11$.
\end{theorem}

Together with Sulanke's example this gives $9\le\chi_2\le11$, establishing
the upper bound in Gethner's conjecture. This answers the question on
proper colouring recorded by Wood at the 2018 Barbados Graph Theory
Workshop~\cite[Problem 2]{Barbados}.
At the same workshop Kr\'al'~\cite[Problem 4]{Barbados} asked for a
constant $c>1/12$ guaranteeing an independent set of size at least $cn$
in every $n$-vertex biplanar graph. A largest colour class gives $c=1/11$.

\paragraph{Constructions and restricted cases.}
Boutin, Gethner and Sulanke~\cite{BGS} constructed $9$-critical biplanar
graphs on $12$ to $16$ vertices. Gethner and Sulanke~\cite{GS} found
examples on $17$ vertices with independence number two, where counting
alone forces nine colours. On $19$ vertices the same argument would
force at least ten. They therefore asked whether a biplanar graph on
$19$ vertices can have independence number two~\cite[Open Problem 1(a)]{GS}.

Albertson, Boutin and Gethner~\cite{ABG} studied the thickness and
chromatic number of uniform clique blow-ups. A candidate proposed by
Gethner~\cite{Gethner} replaces the vertices of $C_5$ by cliques of
orders $4,4,4,4,3$ and joins consecutive cliques completely.
Kirchweger, Scheucher and Szeider~\cite{KSS} showed
by a SAT computation that this graph is not biplanar and that all
biplanar graphs on at most $13$ vertices are nine-colourable.
Trivedi~\cite{Trivedi} proved nine-colourability for every biplanar
clique blow-up of $C_5$. Szeider~\cite{SzeiderAlpha} settled the
$19$-vertex question by proving that every biplanar graph of independence
number at most two is nine-colourable.

Hendrey and Wood~\cite{HW} proved that biplanar graphs can be coloured
from lists of size eight with every monochromatic component of order at
most $405$. Szeider's fractional bound $\chi_f(G)\le53/5$ for biplanar
graphs~\cite{SzeiderFractional} gives $\alpha(G)\ge5|V(G)|/53$.

\paragraph{Density of critical graphs.}
The bound of Kostochka and Yancey~\cite{KY} gives at least
\mbox{$(65n-54)/11$} edges in a $12$-critical graph on $n$ vertices. Its
leading coefficient is just below six. Kelly and Postle~\cite{KP} studied how
excluding large cliques improves the density bound for $k$-critical
graphs when $k$ is large. For $k=12$ and clique number at most
eight we obtain the coefficient
six on an \emph{induced subgraph}. Indeed, by Theorem~\ref{goal}, every
$K_9$-free graph of chromatic number at least twelve has a set $X$ of at
least two vertices with $e(X)\ge6|X|-8$.

The class $\calC$ is hereditary. The two planar facts that put all
biplanar graphs in $\calC$ are proved in Appendix~\ref{planar}.
The rest of the argument takes place entirely in $\calC$.

\subsection{Critical lists and the potential}

Fix a palette $[11]=\{1,\ldots,11\}$ and lists $L(v)\subseteq[11]$,
possibly empty. A colouring must assign distinct colours to adjacent
vertices and use a colour from each vertex's list. The instance $(G,L)$
is \emph{critical} if it admits no colouring but every proper induced
subgraph is colourable with the inherited lists. Write $V=V(G)$ and set
\[
 t_v=d(v)-|L(v)|,\qquad r_v=11-|L(v)|,\qquad p_v=r_v+t_v .
\]
In a critical instance every \emph{excess} $t_v$ is nonnegative, since
otherwise a colouring of $G-v$ extends to $v$. Call $v$ \emph{low} if
$t_v=0$ and \emph{high} otherwise. For $A\subseteq V$ put
\[
  T(A)=\sum_{v\in A}t_v,\qquad
  D(A)=4|A|+2T(A)-e(A),\qquad D=D(V).
\]
Throughout, $D(A)$ uses the degrees in $G$. A change of instance,
including a change to degrees in an induced subgraph, will be indicated
explicitly.

The coefficients reflect two elementary counts. For full lists one has
\[
  D=4|V|+2\bigl(2e(V)-11|V|\bigr)-e(V)=3e(V)-18|V|,
\]
so \eqref{sparse} forces $D<0$ as soon as $|V|\ge2$. At the other
extreme, if every vertex is high then $D\ge6|V|-e(V)\ge9$ for
$|V|\ge2$. It will suffice to understand the critical instances below
this threshold.

On a clique of low vertices the value is $4q-\binom q2$, where $q$ is
its order. The minimum over $1\le q\le8$ is four, attained at both ends.
Four is also the amount counted twice when we split at a cutvertex.
This explains the role of singletons and eight-cliques in the next theorem.

\begin{theorem}\label{main}
If $(G,L)$ is critical and $G\in\calC$, then $D\ge4$. If $D\le8$,
the graph and its excesses occur in the following table.
\end{theorem}
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}cllc@{}}
\toprule
&Graph&Excesses&$D$\\
\midrule
1 & $K_1$ or $K_8$ & $T(V)=h\le2$ & $4+2h$\\
2 & $K_2$ or $K_7$ & all low & $7$\\
3 & $K_8$ joined to $K_1$ or $K_8$ by one edge & all low & $7$\\
4 & $K_8$ joined to $K_1$ or $K_8$ by two edges & $t_u=1$, others low & $8$\\
\bottomrule
\end{tabular}
\end{center}
\noindent
In rows 3 and 4 the cliques are disjoint and the displayed edges are the
only edges between them. The two edges in row 4 have a common end $u$
in the second clique.

\begin{proof}[Proof of Theorem~\ref{goal} from Theorem~\ref{main}]
Give every vertex the full palette. If a colouring is impossible, take a
minimal uncolourable induced subgraph $H$. It has at least two vertices
and is in $\calC$, so its potential is $3e(H)-18|V(H)|\le-27$,
contrary to Theorem~\ref{main}.
\end{proof}

\paragraph{Strategy.}
In a minimal counterexample to Theorem~\ref{main}, the table will
describe even the proper vertex sets of potential at most eight.
At a low vertex $v$ we first show that $L(v)$ contains all neighbouring
lists. We can then give two nonadjacent neighbours a common colour.
The resulting obstruction $U$ avoids $v$ and has few edges to the rest
of the graph outside the prescribed pair. Section~\ref{compare} compares
two choices of the pair. This will rule out all the pairs we need at
an end block of the subgraph induced by low vertices. We give the
argument through to this contradiction before checking the local
estimates in Section~\ref{local}.

\section{Small sets in a critical graph}\label{minimal}

Choose a counterexample to Theorem~\ref{main} with as few vertices as
possible. Thus $D\le8$, and the theorem applies to all smaller critical
instances in $\calC$, with arbitrary lists. Criticality gives connectivity.
If $G$ is complete of order $q$, then $q\le8$ and
$4q-\binom q2+2T(V)\le8$ gives row 1 or 2. Hence $G$ is incomplete.
There must be a low vertex, since otherwise
\begin{equation}\label{allhigh}
 D\ge6|V|-e(V)\ge9 .
\end{equation}

\subsection{Splitting at a cutvertex}
Suppose $u$ is a cutvertex. Split $G$ into two proper induced subgraphs meeting just
at $u$ and covering all edges, both of order at least two. For every $\alpha\in L(u)$,
one or both sides fail to admit a colouring with $\alpha$ at $u$. Assign $\alpha$ to
the list at $u$ on exactly one failing side. Leave all other lists unchanged. Each of
the two instances is critical. Indeed, after a vertex other than $u$ is deleted on one
side, a colouring of the resulting global graph uses at $u$ a colour feasible on the
intact side, hence assigned to the side of the deletion. Deletion of $u$ itself is
immediate.

The excesses at $u$ on the two sides sum to $t_u$, so
$D_1+D_2=D+4\le12$. Each value is at least four, hence both are at
most eight. One side must be $K_8$, since every other possibility of
order at least two has value at least seven. If both are $K_8$ then
$d(u)=14$, whence $t_u\ge3$ and $D\ge4+2\cdot3=10$.

Otherwise the $K_8$ side has value at most five, hence four, and all
its vertices are low there. On the other side $t_u\le1$ and the degree
of $u$ is at most $11+t_u-7\le5$. By the table $u$ is an endpoint
of $K_2$ or the singleton in row 3 or 4. Gluing back the first clique
gives row 3 or 4 in each case. We conclude that $G$ is $2$-connected.

\subsection{Passing to an induced set}
Write $e(A,B)$ for the number of edges between disjoint sets,
$\del A=e(A,V\setminus A)$ and $d_A(x)=|N(x)\cap A|$. We identify
sets with their induced subgraphs, use $A\pm x$ for adding or removing
$x$, and say that a vertex \emph{sees} its neighbours. Since
$d(v)=11-p_v+2t_v$,
\begin{equation}\label{comp}
 D(V\setminus A)=D+\del A-D(A),\qquad D(V-v)=D+7-p_v.
\end{equation}

\begin{lemma}\label{small}
Every nonempty proper set $A$ has $D(A)\ge4$. If $D(A)\le8$, then
$G[A]$ and its original excesses occur in the table, or $G[A]$ is a
disjoint union of two cliques of orders in $\{1,8\}$, all vertices low.
\end{lemma}
\begin{proof}
Induct on $|A|$ within $G$. Colour $G-A$ and delete the colours seen
there from the lists in $A$. Take a minimal uncolourable induced set
$B\subseteq A$ with these reduced lists. Its recomputed excesses satisfy
\[
 0\le t'_u\le t_u-d_{A\setminus B}(u) \qquad (u\in B),
\]
since every edge out of $A$ costs at most one colour and an edge into
$A\setminus B$ costs none. Theorem~\ref{main} on the smaller instance
gives $D(B)\ge4+2e(B,A\setminus B)$.

If $B=A$ and $D(A)\le8$, the new instance occurs in the table. Restoring
the original excesses raises the potential by two per unit of excess.
A positive increase is possible only in row 1 and leaves us in that row.
If $B\ne A$, induction on set size gives
\[
 D(A)=D(B)+D(A\setminus B)-e(B,A\setminus B)\ge8+e(B,A\setminus B).
\]
Equality at eight requires two sets of value four without edges between
them. The assertion follows by induction on each set.
\end{proof}

\subsection{How many neighbours can a vertex have in a clique?}

We use Hall's criterion~\cite{Hall}. A clique is list-colourable exactly when every
$j$ lists have at least $j$ colours in their union. For sufficiency,
induct on the order. If a nonempty proper subfamily attains equality,
colour it first. Deleting its colours preserves the condition on the
other lists, by applying it to subfamilies enlarged by the tight one.
Otherwise colour any vertex first and delete its colour from the other
lists. Again the condition persists.

\begin{lemma}\label{contacts}
Let $Q$ be a $q$-clique with $T(Q)\le q-2$. If $x\notin Q$ has $b$ neighbours in $Q$, then
\[
  (q-b)(b-t_x-1)\le T(Q).
\]
In particular, if $b<q$ and $T(Q)<q-2-t_x$, then $b\le1+t_x$.
\end{lemma}
\begin{proof}
We may assume $b\ge t_x+2$, since otherwise the bound is immediate. Fix a colouring of
$G-x$. There are at least $b-t_x$ choices for $x$ ignoring $Q$. Keep the colours
outside $Q+x$ fixed. For each choice at $x$, the remaining lists on $Q$ have sizes at
least $q-1-t_v$ and fail Hall's condition. A deficient proper subset of size $j$ would
have lists of size at most $j-1$ on its vertices, requiring $T(Q)\ge j(q-j)\ge q-1$.
Hence the union has at most $q-1$ colours. Each possible choice at $x$ must occur on
$Q$ in the fixed colouring, and all other $q-1$ colours of that colouring remain in
the union. Consequently every nonneighbour of $x$ in $Q$ has a residual list contained
in the original $q$ colours of $Q$ minus \emph{all} possible choices for $x$. As the
residual list at each such vertex $u$ has size at least $q-1-t_u$, we get $t_u\ge
b-t_x-1$. Summing proves the inequality. On $t_x+2\le b\le q-1$ its left side is at
least $q-2-t_x$, proving the last assertion.
\end{proof}

We will often use the weaker consequence $b\le1+t_x+T(Q)$ for
$b<q$. Our first application is a bound on every list size.
\begin{lemma}\label{min}
For every $v$ we have $p_v\le6$. Thus $|L(v)|\ge5+t_v$ and $d(v)\ge5+2t_v$.
\end{lemma}
\begin{proof}
If $p_v\ge7$, then $F=V-v$ is connected and $D(F)\le8$ by \eqref{comp}. Put $b=d(v)$
and $s=|L(v)|$. We have
\[
 D(F)+4+b-2s=D\le8,\qquad b\ge2.
\]
Here $s\ge1$ by criticality. If $G[F]$ is a clique, its order $q$ is seven or eight
since $G$ is incomplete. Lemma~\ref{contacts} gives $T(F)\ge(q-b)(s-1)$ and the
displayed inequality gives $2T(F)+b\le2s$. For $s\ge2$ these force $b\le2$, but then
$T(F)\ge5(s-1)>s-1$. For $s=1$ the inequalities force $b=2$, $D(F)=4$, giving row 4
with a singleton.

Otherwise $F$ has the form of row 3 or 4. Put $\eta=D(F)-7\in\{0,1\}$. Then
$b\ge3+\eta+2t_v$. On the other hand $v$ sees at most $1+t_v+T(Q)$ vertices on each
eight-clique $Q$ by Lemma~\ref{contacts}, since $d_Q(v)\le7$ by $K_9$-freeness. The
sum of $T(Q)$ over the one or two eight-cliques is at most $\eta$. Counting also the
possible singleton gives $b\le2+2t_v+\eta$, a contradiction.
\end{proof}

\section{Fixing a common colour}\label{fix}

\subsection{The separation}
Let $v$ be low. Take an independent set $S\subset N(v)$ of size one or two and assign
a common allowed colour $\alpha$ to all its members. For a singleton require
$\alpha\notin L(v)$. We call the members of $S$ \emph{terminals}. Delete $S$ and
strike $\alpha$ from the lists at its neighbours. The resulting instance is
uncolourable, since a colouring would extend over $S$. Choose a minimal uncolourable
induced set $U$ in it. Set $W=V\setminus(U\cup S)$. We have $v\in W$ since its
remaining list is larger than its remaining degree. For the resulting partition
$(W,S,U)$ write
\[
 k=e(W,U),\quad b_i=d_W(i),\quad m_i=d_U(i)\quad(i\in S),
 \qquad m=\sum_{i\in S} m_i,\qquad p=\sum_{i\in S}p_i .
\]
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,point/.style={circle,inner sep=1.65pt,fill=ink}]
\filldraw[rounded corners=9pt,draw=ink!70,fill=faint] (-5.35,-1.16) rectangle (-1.83,1.16);
\filldraw[rounded corners=9pt,draw=ink!70,fill=faint] (1.83,-1.16) rectangle (5.35,1.16);
\node[ink] at (-4.65,.72) {$W$};
\node[ink] at (4.65,.72) {$U$};
\node[point,label=left:$v$] (v) at (-2.72,0){};
\node[point,label=above:$x$] (x) at (0,.74){};
\node[point,label=below:$y$] (y) at (0,-.74){};
\draw[ink,semithick] (x)--(v)--(y);
\foreach \z in {.45,.69,.93} {
 \draw[ink] (x)--(2.62,\z) node[point,inner sep=1.1pt] {};
 \draw[ink] (y)--(2.62,-\z) node[point,inner sep=1.1pt] {};
}
\node[above,inner sep=1pt] at (1.27,.89) {$m_x$};
\node[below,inner sep=1pt] at (1.27,-.89) {$m_y$};
\draw[rust,semithick,dashed] (-2.14,0) node[point,fill=rust]{} -- (2.14,0) node[point,fill=rust]{} node[midway,fill=white,inner sep=3pt] {$k$ edges};
\end{tikzpicture}
\par\smallskip
\parbox{.86\linewidth}{\small\emph{The two-terminal case.}
Only the edges $vx,vy$ are shown on the left. The $m_x+m_y$ edges
from the terminals into $U$ cost at most one colour per vertex of $U$.
The $k$ edges from $W$ into $U$ cost no colours at all.}
\end{center}
For $u\in U$ let $\epsilon_u=1$ if its list lost $\alpha$ and $0$ otherwise. Put
$z=\sum_{u\in U}(d_S(u)-\epsilon_u)=m-\sum_{u\in U}\epsilon_u\ge0$. Thus $m-z$ is the
number of vertices of $U$ losing a colour,
in particular $m-z\le|U|$. Use $D',T'$ for the parameters on $U$ with its new lists
and internal degrees. At each $u\in U$ we have
\[
 0\le t'_u=t_u-d_W(u)-\bigl(d_S(u)-\epsilon_u\bigr).
\]
Thus a low vertex of $U$ misses $W$ and sees at most one terminal.
Summing gives \eqref{loss} below. In \eqref{pin} each edge from $W$
to $U$ contributes two units of excess weight to $D(U)$ and is counted
once with a minus sign in $D$. This leaves a net cost of one.
\begin{align}
 T(U)&=T'+k+z,\qquad D(U)=D'+2k+2z,\label{loss}\\
 D(W)+k+2z+D'&=D+7|S|-p,\label{pin}\\
 D(W\cup S)&=D+m-D'-k-2z.\label{other}
\end{align}
Indeed, independence of $S$ gives
$D=D(W)+D(U)-k+\sum_{i\in S}(p_i-7)$, which yields \eqref{pin}
by \eqref{loss}. Equation~\eqref{other} follows from \eqref{comp}
and \eqref{loss}.

The lists on $U$ have sizes at least $|L(u)|-1\ge4+t_u$ by
Lemma~\ref{min}, so $\delta(G[U])\ge4$. By minimality of $G$ we have
$D'\ge4$. If $D'\le8$, the minimum degree leaves just three possibilities
in the table,
\begin{equation}\label{Utypes}
 K_7,\qquad K_8,\qquad
 \text{two eight-cliques joined as in row 3 or 4}.
\end{equation}
For $K_7$ we have $T'=0$ and $D'=7$. For $K_8$ we have $D'=4+2T'$
with $T'\le2$. For the two cliques $D'=7+T'$ with $T'\le1$.

\subsection{Three local estimates}

We state the three estimates together so that the comparison argument
can be read independently of their proofs, given in Section~\ref{local}.
First take $S=\{x\}$. By \eqref{pin} and $2$-connectivity,
$D(W)+D'\le14$. Thus at least one of the two sides occurs in the
small-set classification. The possibilities turn out to be incompatible
with the number of neighbours required at $x$.
\begin{lemma}\label{inclusion}
If $v$ is low and $x\in N(v)$, then $L(x)\subseteq L(v)$. In particular, adjacent low
vertices have identical lists.
\end{lemma}

Fix a low vertex $v$, and write $d=d(v)$ and $r=11-d$. By Lemma~\ref{inclusion} all
its neighbours $i$ have $r_i\ge r$. Call a pair $S$ of nonadjacent neighbours
\emph{eligible} if it contains a high vertex. Any eligible pair has a common colour.
Two high vertices have lists of size at least six each by Lemma~\ref{min}. A low
member of a mixed pair has list $L(v)$, containing the list of the high member. For
this choice of $S$, equation~\eqref{pin} gives
\begin{equation}\label{pair}
 p\ge1+2r,\qquad D(W)+k+2z+D'+p\le22.
\end{equation}

The right side of \eqref{pair} now allows both $D(W)$ and $D'$ to
exceed eight. The next estimates show that they must do so.
\begin{lemma}\label{W}
For every eligible pair $D(W)\ge9$ and $D(W\cup S)\ge9$.
\end{lemma}

\begin{lemma}\label{U}
For an eligible pair $D'\ge9$.
\end{lemma}

\subsection{Edges leaving a large clique}

We record one consequence of Lemma~\ref{inclusion} that is useful on
both sides of a separation. Let $Q$ be a clique of order $q\in\{7,8\}$
containing a low vertex. Its low vertices have the same degree, and this
degree is at least $q$. Indeed, if it were $q-1$, every list on $Q$
would have size at most $q-1$. Then $\del Q\le T(Q)$, so
\eqref{comp} and Lemma~\ref{small} give
\[
 4\le D(V\setminus Q)\le 8-\left(4q-\binom q2\right)-T(Q).
\]
The only possibility is $q=8$ and $T(Q)=0$, contrary to connectivity.

Suppose now that $Q\subseteq U$. Each low vertex of $Q$ has a neighbour
outside $Q$. If none of its neighbours lies in $U\setminus Q$, it
has exactly one external neighbour, a terminal $i$. Its degree is
then $q$, so list inclusion gives $r_i\ge11-q$. Counting one edge per
low vertex gives
\begin{equation}\label{escape}
 q-T(Q)\le e(Q,U\setminus Q)+
 \sum_{\substack{i\in S\\r_i\ge11-q}}d_Q(i).
\end{equation}

Thus if both terminal lists have more than $q$ colours, all
$q-T(Q)$ required edges go into $U\setminus Q$. For eight-cliques we shall also
need the case where one terminal list has exactly eight colours.

\section{Comparing two separations}\label{compare}

Fix a low vertex $v$ admitting an eligible pair. For each eligible pair at $v$ choose
a common allowed colour and one minimal obstruction $U$ as above. These choices may
differ from pair to pair. Call the resulting triple $(W,S,U)$ its separation, and call
the $k$ edges between $W$ and $U$ crossing edges. No connectivity of $W$ is assumed.

Since $D(W),D'\ge9$, equations \eqref{pair} and \eqref{loss} give
\begin{equation}\label{sizes}
 \begin{split}
 &p+k\le4,\qquad r\le1,\qquad k\le3-2r,\qquad d\ge10,\\
 &9\le D(W)\le13-p-k,\qquad 9+2k\le D(U)\le13-p+k .
 \end{split}
\end{equation}

For the upper bound on $D(U)$, substitute $D'=D(U)-2k-2z$ into \eqref{pair}. A low
terminal has $r_i=r$ and a high one has $t_i\ge1$, so $r_i\le3$ for every terminal.

We shall also use the sum bound and a lower bound on $m$,
\begin{equation}\label{joints}
 D(W)+D(U)\le22-p+k,\qquad
 m=D(W\cup S)-D+D'+k+2z\ge10 .
\end{equation}
These follow from \eqref{loss}--\eqref{other} and
Lemmas~\ref{W} and~\ref{U}. Thus the two terminals
together must send at least ten edges into $U$, whereas $W$ sends at
most three. Our aim is to show that the terminals have too many neighbours
near $v$ to do this.

\subsection{Small cuts inside the obstruction}

\begin{lemma}\label{robust}
For each terminal $i$ with partner $j$ we have
\begin{equation}\label{mi}
 m_i\ge3+p_j+k.
\end{equation}
Moreover, a nonempty subset $C\subseteq U$ with $e(C,U\setminus C)\le3$ has $D(C)\ge9$.
\end{lemma}
\begin{proof}
We first prove $D(W+i)\ge9$. Otherwise $v$ has degree at least $d-1-k\ge7$ in $W+i$.
By Lemma~\ref{small} it belongs to an eight-clique $Q$ with $T(Q)\le2$. At least five
low vertices of $Q$ belong to $W$, since at most two vertices are high and only $i$
might be outside $W$. Their degrees in $G$ are all $d\ge10$ by Lemma~\ref{inclusion}.
They therefore send at least $5(10-7)=15$ edges out of $Q$. By the table at most two
of these stay in $W+i$. At most seven go to $j$ by $K_9$-freeness, and at most $k\le3$
go to $U$ because we counted only edges starting in $W$. This accounts for at most
twelve edges.

Using $d(i)=d_W(i)+m_i$ and independence of the terminals, we obtain
\[
 9\le D(W+i)=D(W)+4+2t_i-d_W(i)
   =D(W)-7+p_i+m_i\le 6-p_j-k+m_i.
\]
This proves \eqref{mi}.

For the second assertion consider a clique $Q\subseteq U$ of order $q\in\{7,8\}$ with
$T(Q)\le2$. We claim that
\begin{equation}\label{internal}
 e(Q,U\setminus Q)\ge q-T(Q)-2 .
\end{equation}
Indeed the sum in \eqref{escape} vanishes for $q=7$ since $r_i\le3$.
For $q=8$ a contributing terminal has $r_i\ge3$. It is high since a
low terminal has $r_i=r\le1$. Thus $p_i\ge4$, so it is unique and
$t_i=1$ by \eqref{sizes}. It sees at most two vertices of $Q$ by
$K_9$-freeness and Lemma~\ref{contacts}. This proves \eqref{internal}.

Suppose now that $D(C)\le8$. We count edges from $C$ into $U\setminus C$ in all cases
of Lemma~\ref{small}.
\begin{itemize}[nosep,label=$\bullet$]
\item If $C$ is an eight-clique we obtain at least $8-2-2=4$ edges by
\eqref{internal}. If it is a seven-clique, all its vertices are low and we obtain at
least five.
\item In rows 3 and 4, or when $C$ is disconnected and contains an eight-clique,
choose an all-low eight-clique $Q$ in $C$. Here \eqref{internal} gives
\[
 e(C,U\setminus C)\ge e(Q,U\setminus Q)-e(Q,C\setminus Q)\ge6-2=4.
\]
\item Otherwise $1\le|C|\le2$, so the minimum degree four inside $U$ gives at least
$4|C|-2\binom{|C|}{2}\ge4$ edges.
\end{itemize}
All cases contradict $e(C,U\setminus C)\le3$.
\end{proof}

\subsection{Pairs with one common terminal}

The next lemma is the main comparison. In applications we fix $x$ and
choose $y$ to maximise $|U|$. We need only check that $w$ lies outside
$U$. The conclusion simultaneously makes the two obstructions disjoint
and reduces the bound on the crossing counts from three per separation
to at most one in total.

\begin{lemma}\label{cross}
Consider two distinct eligible pairs $S=\{x,y\}$ and $S_1=\{x,w\}$ at $v$, and use
subscript $1$ for the second separation. If $w\notin U$ and $|U|\ge |U_1|$, then
$U\cap U_1=\varnothing$, $y\notin U_1$ and
\begin{equation}\label{comparison}
 p_x+p_y+p_w+k+k_1+\mathbf 1_{yw\in E(G)}\le2 .
\end{equation}
\end{lemma}
\begin{proof}
In the array below each cell is the intersection of its row and column. The terminal
$w$ belongs to $W$ by hypothesis. Only the position of $y$ is undecided.
\[
\begin{array}{c|ccc}
         & W_1 & S_1 & U_1\\ \hline
 W       & A & \{w\} & B\\
 S       & \{y\}\cap W_1 & \{x\} & \{y\}\cap U_1\\
 U       & C & \varnothing & F
\end{array}
\qquad
\begin{aligned}
 v&\in A,\\
 W&=A\mathbin{\dot\cup}B\mathbin{\dot\cup}\{w\},\\
 U&=C\mathbin{\dot\cup}F .
\end{aligned}
\]

\step{Step 1. The common part satisfies $D(A)\ge9$.}
We prove this before deciding whether $U$ and $U_1$ overlap. Since $A$ lies in both
$W$ and $W_1$,
\[
 e(A,U\cup U_1)\le k+k_1,\qquad
 d_A(v)\ge d-3-k-k_1\ge 2 .
\]
Indeed the other possible neighbours outside $A$ are $x,y,w$, and \eqref{sizes} gives
$d=11-r$, $k,k_1\le3-2r$.

If $D(A)\le8$, then by Lemma~\ref{small} the low vertex $v$ of internal degree at
least two belongs to a seven- or eight-clique in $A$. In the seven-clique case with no
eight-clique containing $v$, $A$ itself is an all-low seven-clique. Its boundary has
size at least $7(10-6)=28$, whereas at most $3\cdot7+k+k_1\le27$ edges are available.

For an eight-clique $Q$ containing $v$ put $h=T(Q)\le2$. Each of its at least $8-h$
low vertices has degree $d$. At most two boundary edges stay in $A$. Each
$i\in\{x,y,w\}$ sees at most $1+t_i+h$ vertices of $Q$ by Lemma~\ref{contacts}, as
none sees all eight. Counting edges to the union of the two opposite sides only once
gives
\[
 (8-h)(d-7)\le\del Q\le2+k+k_1+3+t_x+t_y+t_w+3h.
\]
Since $p_x+p_y+k\le4$, $p_x+p_w+k_1\le4$ and $r_x,r_y,r_w\ge r$, we have
$t_x+t_y+t_w+k+k_1\le8-4r$. Thus
\[
 (8-h)(4-r)\le13+3h-4r .
\]
At $h=2$ this would give $24\le19$ for $r=0$ and $18\le15$ for $r=1$. Smaller $h$ only
strengthens the contradiction.

\step{Step 2. The opposite sides are disjoint.}
If $C=\varnothing$, then $U\subseteq U_1$ and the size hypothesis implies equality. In
that case $w\in W$ and $y\in W_1$. Applying \eqref{mi} twice yields
\[
 k\ge d_U(w)=d_{U_1}(w)\ge3+p_x+k_1,\qquad
 k_1\ge d_{U_1}(y)=d_U(y)\ge3+p_x+k,
\]
an impossibility.

Thus $C\ne\varnothing$. Suppose also $F\ne\varnothing$. The partition
$U=C\mathbin{\dot\cup}F$ has $e(C,F)\le k_1\le3$, so Lemma~\ref{robust} applies to
both parts and gives
\[
 18\le D(C)+D(F)=D(U)+e(C,F)
       \le13-p+k+k_1\le18 .
\]
Equality forces $p=1$, $k=k_1=3$, $e(C,F)=k_1$ and $D(U)=15$.
Hence $D(W)=9$ by \eqref{joints} and \eqref{sizes}. Thus every crossing edge of the
second separation joins $C$ to $F$. In particular $y\in W_1$ because $vy$ cannot be
such an edge, and $e(A,B)=0$.

Now $U_1=B\mathbin{\dot\cup}F$. Since $w$ sees at least $3+p_x+k_1\ge6$ vertices in
$U_1$ but at most $k=3$ in $F\subseteq U$, we have $B\ne\varnothing$. Moreover
$e(B,F)\le k\le3$, so Lemma~\ref{robust} applied inside $U_1$ yields $D(B)\ge9$. Now
$e(A,B)=0$, so Step 1 and $d_W(w)\le d(w)$ yield
\[
 9=D(W)=D(A)+D(B)+4+2t_w-d_W(w)
   \ge9+9-7+p_w\ge11 .
\]
Thus $F=\varnothing$.

\step{Step 3. Count in $W$.}
We have $U\subseteq W_1$. If $y\in U_1$, the edge $vy$ and the $m_y$ edges from $y$ to
$U$ are distinct crossing edges of the second separation, forcing $k_1\ge1+3+k>3$.
Thus $y\in W_1$ and $B=U_1$.

Write $\delta=\mathbf 1_{yw\in E(G)}$. In the decomposition
$W=A\mathbin{\dot\cup}U_1\mathbin{\dot\cup}\{w\}$ we have $e(A,U_1)\le k_1$ and
$d_W(w)\le d(w)-\delta$ since $y\notin W$. Therefore
\begin{align*}
 13-p_x-p_y-k
 &\ge D(W)=D(A)+D(U_1)-e(A,U_1)+4+2t_w-d_W(w)\\
 &\ge 9+(9+2k_1)-k_1-7+p_w+\delta
 =11+k_1+p_w+\delta .
\end{align*}
This is precisely \eqref{comparison}.
\end{proof}

\subsection{Counting partners in the neighbourhood of a low vertex}

\begin{lemma}\label{none}
Let $v$ be low. Suppose that among its low neighbours, each is
nonadjacent to at most one other. Then there is no eligible pair at $v$.
\end{lemma}
\begin{proof}
Suppose there is an eligible pair at $v$. For $x\in N(v)$ put
\[
 P_x=\{y\in N(v)\setminus\{x\}:\{x,y\}\text{ is eligible}\},
 \qquad a_x=|P_x|.
\]
For brevity denote the chosen set and crossing count of the pair $\{x,y\}$ by
$U_y,k_y$ when $x$ is fixed. Two facts will be used repeatedly.
\begin{itemize}[label=$\bullet$]
\item If $a_x>0$, choose $y\in P_x$ maximising $|U_y|$. At most $k_y$ partners belong
to $U_y$, by their edges to $v$. For every $w\in P_x\setminus(U_y\cup\{y\})$,
Lemma~\ref{cross} gives
\[
 p_x+p_y+p_w+k_y+k_w+\mathbf 1_{yw\in E(G)}\le2 .
\]
Whenever such a $w$ exists, the comparison gives $p_x\le2$. For each such $w$,
$k_y=k_w=0$ unless $y,w$ are both low and nonadjacent. Indeed, if $x$ is low then
$y,w$ are both high. If $x$ is high, a positive crossing count requires $p_y=p_w=0$
and $yw\notin E(G)$. By hypothesis at most one $w$ can be exceptional for this fixed
$y$.
\item The sets $U_y$ for partners with $k_y=0$ are pairwise disjoint. For any two,
compare the larger with the smaller using Lemma~\ref{cross}. A set with zero crossing
edges avoids $N(v)$, since $v$ belongs to its $W$ side. Thus the membership condition
of that lemma is automatic. Each of these sets contains at least three neighbours of
$x$ by \eqref{mi}.
\end{itemize}

\step{First, $a_x\le5$ for every $x$.}
If $a_x\ge6$, the maximising pair has at least $a_x-1-k_y\ge2$ other partners outside
$U_y$. At least one comparison is nonexceptional, forcing $k_y=0$. Hence all other
partners are outside $U_y$, and all but at most one of the $a_x$ pairs have zero
crossing edges. The second fact gives
\[
 1+3(a_x-1)\le d(x)\le11+p_x\le13,
\]
where the additional neighbour is $v$. This is impossible for $a_x\ge6$.

\step{Every chosen $U$ is disjoint from $N[v]$.}
Suppose $s=|U\cap N(v)|\ge1$ and choose $u\in U\cap N(v)$. The edge $uv$ to $W$
implies that $u$ is high. Of its neighbours in $N(v)$, at most two are terminals and
at most $s-1$ lie in $U$. Of the $k$ crossing edges, $s$ already end at $v$, so only
$k-s$ can join $u$ to vertices of $W\cap N(v)$. Thus
\[
 a_u=d-1-|N(u)\cap N(v)|\ge d-1-(2+s-1+k-s)=d-2-k\ge6,
\]
contradicting the first step.

\step{In fact $a_x\le1$ for every $x$.}
Once all the sets $U_y$ avoid $N[v]$, any two with the same $x$ are
disjoint. Simply compare the larger with the smaller in Lemma~\ref{cross}.
If $a_x\ge2$, one such comparison also gives $p_x\le2$ and $3r\le2$,
so $d=11$. By \eqref{mi} there are at least $3a_x$ neighbours of $x$
outside $N[v]$. Inside $N[v]$ the vertex $x$ misses, apart from itself,
only its $a_x$ partners and at most one further low vertex. Hence
\[
 13\ge11+p_x\ge d(x)\ge3a_x+(11-a_x-1)=10+2a_x\ge14,
\]
a contradiction.

\step{The final count.}
Take any eligible pair $S$. Each terminal has at least $d-2$ neighbours in $N[v]$, and
$U$ avoids $N[v]$. Using $r_i\ge r=11-d$ for both terminals gives
\[
 m\le\sum_{i\in S}\bigl(d(i)-(d-2)\bigr)
   =4+2r+\sum_{i\in S}(t_i-r_i)
   \le4+p\le8 .
\]
This contradicts $m\ge10$ in \eqref{joints}.
\end{proof}

\section{An end block of low vertices}\label{endblock}

We now complete the proof of Theorem~\ref{main} assuming
Lemmas~\ref{inclusion}--\ref{U}. We prove the end-block case of Gallai's low-vertex
theorem~\cite[Satz~E.1]{Gallai} in the list setting of the degree-choosability
theorem of Borodin~\cite{Borodin} and Erd\H{o}s, Rubin and Taylor~\cite{ERT}.

Choose a component $P$ of the subgraph induced by low vertices, which exists by the
argument at \eqref{allhigh}. All vertices of $P$ have the same original list $L$ by
Lemma~\ref{inclusion}. Colour $G-P$ and remove the colours seen from each vertex of
$P$. The residual list sizes are at least the degrees in $P$, and $P$ cannot be
coloured.

\paragraph{Finding an end block.}
We record the elementary graph facts we need. In a connected graph $J$ with a
cutvertex, choose a pair $(a,Y)$ with
$a$ a cutvertex and $Y$ a component of $J-a$, minimising $|Y|$. Then $J[Y+a]$ is an
edge or is $2$-connected, and vertices of $Y$ have no neighbours outside $Y+a$.
Indeed, deletion of $a$ leaves $Y$ connected. Any other cutvertex of $J[Y+a]$ would
separate a smaller component from $a$ in $J$ as well. The same argument works if $Y$
is chosen smallest among such components contained in a prescribed component of $J-b$
for some cutvertex $b$.

If $P$ has a cutvertex, take such a block $B=P[Y+a]$ and call $a$ the attachment.
Otherwise take $B=P$ with no attachment. All vertices of $B$ except the possible
attachment have all their low neighbours in $B$.

\paragraph{Why the block is a clique or an odd cycle.}
This is clear for a block of order at most two. Suppose $B$ is $2$-connected. Greedily
colour $P-B$ in decreasing order of distance from $B$. Each vertex has a neighbour
closer to $B$ still uncoloured. The lists left on $B$ have sizes at least the degrees
in $B$. If there is a strict inequality at a vertex of a connected graph with these
list bounds, we may colour greedily in decreasing order of distance from that vertex,
finishing there. If two lists differ on $B$, some adjacent vertices $u,w$ have
different lists. Interchanging them if necessary, give $u$ a colour absent from the
list of $w$. Now $B-u$ is connected and $w$ has strict inequality, a contradiction.
Hence all lists on $B$ are equal and $B$ is regular of degree $b$ equal to their size.

For $b=2$ only an odd cycle can fail to be coloured. For $b\ge3$, suppose $B$ is not
complete. Following Lov\'asz's proof~\cite{Lovasz} of Brooks' theorem~\cite{Brooks},
we find a vertex $w$ with nonadjacent neighbours $u_1,u_2$ such that
$B-\{u_1,u_2\}$ is connected. If deletion of any two vertices preserves connectivity, use
the first three vertices of a shortest path between nonadjacent vertices, with $w$ in
the middle. Otherwise choose $w$ so that $J=B-w$ has a cutvertex $a$. In two different
components of $J-a$, separately choose minimal sets $Y_1,Y_2$ by the minimal-component
construction above, with respective attachments $a_1,a_2$ in $J$. Neither attachment
is in the other set, since there are no edges between the two components. Each $Y_i$
contains a neighbour $u_i$ of $w$, as otherwise $a_i$ would disconnect $B$. These two
neighbours are nonadjacent. Deleting them leaves $J$ connected, since each remaining
part of $Y_i$ is still connected to $a_i$ and all connections to the rest of $J$ are
through $a_i$. Also $w$ retains a neighbour because $b\ge3$.

Give $u_1,u_2$ the same colour. The remaining graph is connected, and $w$ has lost two
neighbours but only one colour. Greedy colouring towards $w$ finishes, a
contradiction. This proves the asserted structure of $B$.

\paragraph{The contradiction.}
If $B$ is a clique, choose a vertex $v$ of $B$ other than the possible attachment. Its
low neighbours form a clique. By Lemma~\ref{none}, $N[v]$ is a clique. Every vertex
there has its list contained in $L$, of size $d(v)$. Hence $G[N[v]]$ is already
uncolourable. Criticality makes $G$ a clique, a contradiction.

Otherwise $B$ is an odd cycle $C$ of length $\ell\ge5$. At each vertex $v$ of $C$
other than the possible attachment, the only low neighbours are the two cycle
neighbours. By Lemma~\ref{none}, its high neighbours form a clique and see both cycle
neighbours. Consecutive nonattachment vertices have identical high neighbourhoods,
since each high neighbour of one sees the other and conversely. These vertices form a
path or a cycle. Thus the same clique $H$ of high vertices sees the entire cycle,
including its possible attachment. Write $h=|H|$. All lists on $H$ are contained in
$L$, which has size $h+2$. Hence $C\cup H$ cannot be coloured, since only two colours
would remain for the odd cycle. Criticality forces $G=G[C\cup H]$. Here $h\le6$
because $H$ and two consecutive cycle vertices form a clique. Each vertex of $H$ has
$t\ge(h-1+\ell)-(h+2)=\ell-3$. Consequently
\[
 \begin{aligned}
 D&\ge4(\ell+h)+2h(\ell-3)-\ell-h\ell-\binom h2\\
  &=3\ell+h(\ell-2)-\binom h2\ge15 ,
 \end{aligned}
\]
where the last inequality uses $\ell\ge5$ and $0\le h\le6$. This contradiction
completes the induction, subject to the three local estimates. \hfill$\square$

\section{Proofs of the local estimates}\label{local}

We return to the partition $(W,S,U)$ of Section~\ref{fix}, using only the facts proved
there and in Section~\ref{minimal}. Lemmas~\ref{W} and~\ref{U} use list inclusion,
and Lemma~\ref{U} also uses Lemma~\ref{W}.

\subsection{One terminal and list inclusion}

\begin{proof}[Proof of Lemma~\ref{inclusion}]
We first exclude a graph that arises twice in the proof. Suppose $G$
consists of two eight-cliques $A,B$ joined by a matching of size two.
Since $D=6+2T(V)\le8$, we may assume that $A$ is all low.
By criticality $B$ is colourable. Every colouring of $B$ leaves lists of size at least
seven on $A$,
yet none extends. By Hall's criterion these eight lists coincide and
have size seven. The six untouched lists prescribe this common set,
so each edge of the matching must delete a prescribed colour from an
eight-element list. Thus both matched vertices of $B$ have forced
colours in every colouring of $B$.

At least one of these vertices, say $b$, is low. Delete its forced
colour from $L(b)$, leaving seven colours. A Hall violation on $B$
must involve $b$, since $B$ was colourable. It therefore involves all
eight vertices, with union of size seven. The other matched vertex
has degree eight, so it must account for the entire excess of one.
Consequently the seven original lists away from $b$ all equal this
seven-element union. In a colouring of $B$ one can permute their
colours freely, contradicting the second forced colour.

Now suppose $\alpha\in L(x)\setminus L(v)$ and fix $\alpha$ on $S=\{x\}$ as in
Section~\ref{fix}. Here $k\ge1$ by $2$-connectivity. Write $b=b_x$ and $t=t_x$. We
have
\begin{equation}\label{single}
 D(W)+k+2z+D'\le15-p,\qquad b+m=11-p+2t.
\end{equation}

\step{Case 1. $D'\ge9$.}
Then $D(W)\le5-p$, so $W$ is a low singleton or low eight-clique. A singleton would
give $k=d(v)-1\ge4$ whereas $k\le2-p$. For an eight-clique, $b\le1+t$ by
Lemma~\ref{contacts} and $K_9$-freeness. Now $m\ge10-p+t\ge9$, but
\[
 D(U+x)=D+b+k-D(W)\le 8+(1+t)+(2-p)-4\le7 .
\]
This contradicts Lemma~\ref{small}, since every graph there with value at most seven
has maximum degree at most eight, and $d_U(x)=m$.

\step{Case 2. $U$ is $K_7$ or two eight-cliques as in \eqref{Utypes}.}
Since $D'=7+T'$, we have $D(W)\le7-p$ and $T(U)\le4-p$, so $t\le p\le3$.
For $D(W)\le6$ we have $b\le1+t$, as any eight-clique here has $T(W)\le1<6-t$. For
$D(W)=7$ we have $p=0$, $k=1$ and $b\le2$, except possibly $W=K_7$, $b=7$, by
Lemma~\ref{contacts} on each clique.

If $U$ consists of two eight-cliques, each has total excess at most $4-p<6-t$, so
$m\le2+2t$. This gives $b\ge9-p$, impossible in all cases.

For $U=K_7$, the exceptional possibility $b=7$ gives $m=4$, contradicting
Lemma~\ref{contacts} since $T(U)=1$ and $t=0$. The other cases with $D(W)=7$ would
give $m\ge9$. Thus $D(W)\le6$. Now $7\ge m\ge10-p+t$ forces $p=3,t=0,b=1,m=7$. By
\eqref{single}, $k=1,z=0,D(W)=4$. Here $W$ is a low eight-clique since a singleton
would have degree $b+k=2$.

But $U+x$ and $W$ are now eight-cliques joined by just two edges,
since $b=k=1$. The edges have distinct ends on each side by
$2$-connectivity. This is the excluded graph.

\step{Case 3. $U=K_8$.}
Write $h=T(U)=T'+k+z$. Since $D'=4+2T'$, we have $1\le h\le11-p-D(W)\le7$. If $h=7$,
then $p=0,D(W)=4$ and $b\le1$ by Lemmas~\ref{small} and \ref{contacts}, forcing $m>7$.
Thus $h\le6$ and Lemma~\ref{contacts} applies to $U$. Since $m\le7$ it gives
$m\le1+t+h$. In particular
\begin{equation}\label{bb}
 b=11-p+2t-m\ \ge\ 10-p+t-h\ \ge\ D(W)-1+t .
\end{equation}

If $D(W)\ge9$ then $p\le1$ and \eqref{other} gives
\[
 D(W+x)\le8+(1+t+h)-4-2T'-k-2z\le5+t\le6.
\]
But $b\ge8$, impossible by Lemma~\ref{small}. If $D(W)\le6$, then $b\ge3+t$ by
\eqref{bb}. This rules out a singleton. The only other possibility is an eight-clique
with $T(W)\le1$, where $b\le2+t$, also impossible.

It follows that $7\le D(W)\le8$, $p\le3$ and $b\ge6+t$. On every eight-clique in $W$
we have total excess at most $2<6-t$, hence $x$ sees at most $1+t$ of its vertices.
Thus Lemma~\ref{small} gives $b\le2+2t<6+t$ unless $W$ is a seven-clique completely
seen by $x$ (when $x$ misses a vertex there use Lemma~\ref{contacts} with $q=7$).

In the remaining case $b=7$ implies $t\le1$. Now $h\le4-p\le4<6-t$, so a second
application of Lemma~\ref{contacts} to $U$ gives
\[
 4-p+2t=m\le1+t .
\]
Since $p\le3$ this forces $t=0$, $p=3$, $m=1$. Hence $h=1$, $k=1$ and $z=T'=0$. This
time $W+x$ and $U$ are eight-cliques joined by two edges,
again a matching by $2$-connectivity. This is the same contradiction.
\end{proof}

\subsection{The side containing the low vertex}

\begin{proof}[Proof of Lemma~\ref{W}]
We have an eligible pair $S$. We first rule out an isolated $v$ in $W$,
then apply the table to the component of $v$.

\step{An isolated vertex.}
Suppose $v$ is isolated in $W$. Write $W_0=W-v$. Then $k\ge9-r$ and
\[
 D(W_0)+2z+D'\le9+r-p\le8-r .
\]
If $W_0$ is nonempty then $D(W_0)=D'=4$, $p=1$, $r=0$. Both terminals have degree at
least eleven, and each sees at most two vertices of $W_0$ by Lemmas~\ref{small} and
\ref{contacts}. Thus each has at least $11-1-2=8$ neighbours in $U=K_8$, impossible.

If $W_0$ is empty then $D'\le8$ and $m=20-p+2\sum_{i\in S}t_i\ge22-p$. Since
$m-z\le|U|$, we have
\[
 22-|U|\le p+z\le p+2z\le9+r-D'.
\]
For $|U|\le8$ this gives $14\le5+r$, contrary to $r\le6$. For $|U|=16$ we have
$D'\ge7$, hence $1+2r\le p\le2+r$, forcing $r\le1$ and then $6\le2+r\le3$, again
impossible.

\step{The bound for $W$.}
Suppose $D(W)\le8$. Take the component $B$ of $W$ containing $v$. Since $D$ is
additive over components, $D(W)\ge D(B)$. By Lemma~\ref{small} and \eqref{pair}
\begin{equation}\label{budget}
 D(B)+e(B,U)+p\le18.
\end{equation}
We check the short list of possibilities. All low vertices on a clique containing $v$
have degree $d$ by Lemma~\ref{inclusion}. When $B=K_2$, its vertices are low of equal
degree and the left side is at least $7+2(d-1)-4+2r=23$.

If $B=K_7$ then $r\le3$ since $v$ sees both terminals outside $B$. A terminal missing
some of $B$ sees at most $1+t_i$ vertices there by Lemma~\ref{contacts} with $T(B)=0$.
If both terminals see all of $B$, apply Lemma~\ref{contacts} to the eight-clique
formed with one of them and the remaining terminal. This gives $\sum_{i\in S}t_i\ge6$.
Thus in either case $\sum_{i\in S}d_B(i)-p\le8-2r$, and the left side of
\eqref{budget} is at least $7+7(5-r)-8+2r\ge19$.

Suppose $v$ lies in an eight-clique $Q$ of $B$. Put $h=T(Q)\le2$
and $c=e(Q,B\setminus Q)$. This includes the case $Q=B$. In every
case the table gives $D(B)\ge4+2h+c$. Since $v$ sees both terminals,
$r\le2$. Each terminal sees at most $1+t_i+h$ vertices of $Q$ by
Lemma~\ref{contacts}. Counting just the edges leaving the low vertices
of $Q$ gives
\[
\begin{aligned}
 D(B)+e(B,U)+p
 &\ge (4+2h+c)+(8-h)(4-r)-c-2(1+h)+2r\\
 &=2+(8-h)(4-r)+2r\ge18 .
\end{aligned}
\]
Equality requires $h=r=2$ and both terminals to see $3+t_i$ vertices
of $Q$. Lemma~\ref{contacts} then gives $t_i\ge4$ for each terminal,
so $p_i\ge6$ and $D(B)+p\ge20$.

Finally if $v$ is the singleton attached to an eight-clique, we have row 3. All nine
vertices have degree $d$, which is at least eight by the observation preceding
\eqref{escape}. Thus $r\le3$. Each terminal sees at most $2+t_i$ of them. The boundary
of $B$ has size $8(4-r)+d-2$, since the joining edge uses one incidence on each side.
The lower bound is therefore $7+8(4-r)+d-2-4+2r>18$. This proves $D(W)\ge9$.

\step{The bound for $W\cup S$.}
If $D(W\cup S)\le8$, its component containing $v$ includes two nonadjacent terminals,
one high. It must have row 4, with one terminal the special vertex and the other low.
The low vertex $v$ belongs to an eight-clique and is adjacent to both terminals. They
cannot both belong to that clique since they are nonadjacent. If the high terminal
belongs to the clique of $v$, then $v$ has no neighbour in the other clique, which is
impossible. Thus $v$ and the low terminal lie in the eight-clique on the side opposite
the high terminal. Again $r\le3$, and $k\ge7(4-r)-2$ by counting the exterior edges of
the seven nonterminal vertices of this clique. Hence $D(W)+k+p\ge9+7(4-r)-2+1+2r>18$,
impossible.
\end{proof}

\subsection{The critical instance after fixing two terminals}

\begin{proof}[Proof of Lemma~\ref{U}]
Suppose $D'\le8$. By \eqref{other}, \eqref{pair} and Lemma~\ref{W},
\begin{equation}\label{eqU}
 m\ge D'+1+k+2z,\qquad p+k+2z+D'\le13 .
\end{equation}
If $U=K_7$ then $7\ge m-z\ge8+k+z$, a contradiction. In the two remaining cases
write $J=\{i\in S:r_i\ge3\}$. Only terminals in $J$ contribute to
the sum in \eqref{escape} for an eight-clique.

\step{One eight-clique.}
Let $U=K_8$ and $h=T(U)=T'+k+z$. Substitution of $D'=4+2T'$ in \eqref{eqU} gives
\[
  8\ge m-z\ge5+h+T',\qquad p+h+z+T'\le9 .
\]
In particular $h\le3$. By \eqref{escape},
\[
  8-h\le\sum_{i\in J}m_i .
\]
If $J=S$, then $\sum_{i\in S}t_i+h\le3$ since $p+h\le9$. Thus
$m_i\le1+t_i$ by Lemma~\ref{contacts} and $K_9$-freeness, giving
$m\le5-h$, a contradiction.

We are left with $J=\{i\}$. Then $m_i\ge8-h\ge5$, while $t_i\le3$ by Lemma~\ref{min}.
Since $m_i\le7$, Lemma~\ref{contacts} implies $h\ge6-t_i$ (otherwise $m_i\le1+t_i$).
Therefore $h=t_i=3$, $p_i=6$. The inequality $p+h+z+T'\le9$ forces $p_j=0$ at the
other terminal, $z=T'=0$ and $k=3$. The upper and lower bounds on $m-z$ now coincide.
Collecting these equalities and using \eqref{pair} and Lemma~\ref{W}
gives
\[
 m=8,\qquad D(W)=9,\qquad p_j=0 .
\]

The inequality $(8-m_i)(m_i-4)\le3$ for $i$ alone permits both five and seven
contacts. For $j$, however, $t_j=0$ and $h=3<6-t_j$. Since $m_j<8$ by $K_9$-freeness,
Lemma~\ref{contacts} gives $m_j\le1$. Thus $m_i=7$ and $m_j=1$. Now
\[
 D(W+j)=D(W)-7+p_j+m_j=3,
\]
contradicting Lemma~\ref{small}.

\step{Two eight-cliques.}
Here $D'=7+T'$ and $h=T(U)=T'+k+z$. Thus $p+h\le6$ by \eqref{eqU}.
Sum \eqref{escape} over the two cliques. Each of the at most two edges between
them is counted twice, giving
\[
  16-h\le4+\sum_{i\in J}m_i .
\]
In particular $J\ne\varnothing$, so $\sum_{i\in S}t_i+h\le3$.
Lemma~\ref{contacts} on each clique now gives
\[
 12-h\le m\le4+2\sum_{i\in S}t_i\le10-2h ,
\]
which is impossible.
\end{proof}

This proves all three estimates and hence Theorems~\ref{main}
and~\ref{goal} for the class $\calC$.

\section{Verification of the Lean certificate}\label{verification}
\begingroup
\newcommand{\leanid}[1]{{\small\fontencoding{OT1}\ttfamily\selectfont #1}}

The file \leanid{EarthMoon.lean} defines $\chi_2$ as the supremum of
$\chi(G)$ over all $n\in\mathbb N$ and all graphs on $\{0,\ldots,n-1\}$
covered by two plane drawings. The main declaration is
\begin{center}
\leanid{theorem EM.chi\textsubscript{2}\_le\_eleven}
\enspace$:$\enspace
\leanid{EM.chi\textsubscript{2}}\,$\le 11$.
\end{center}
The layers may place the same vertex at different points. Within each
layer the vertices have distinct positions, each edge is a continuous
curve avoiding all vertices except its ends, and independent edges have
disjoint traces. The statement \leanid{plane\_union\_eleven} in
\leanid{audit/Plain.lean} writes out these hypotheses and concludes that
one map into $\{0,\ldots,10\}$ properly colours both layers.

\paragraph{Correspondence with the proof.}
The first two declarations below are in \leanid{audit/Sparse.lean}.
The file \leanid{ProofMap.md} gives a guide to the remaining sources.
\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Theorem~\ref{goal}, in terms of induced edge counts & \leanid{sparse\_eleven}\\
Density conclusion of the abstract & \leanid{density\_witness}\\
Theorem~\ref{main}, including all four rows & \leanid{EM.revised\_table}\\
Lemma~\ref{inclusion}, inclusion of lists & \leanid{EM.Bad.listInclusion}\\
Lemma~\ref{W}, bounds on $D(W)$ and $D(W\cup S)$ & \leanid{EM.Pair.left}, \leanid{EM.Pair.west}\\
Lemma~\ref{U}, bound on $D'$ & \leanid{EM.Pair.east}\\
Lemma~\ref{robust}, terminal degrees and small cuts & \leanid{EM.Sep.mi}, \leanid{EM.Sep.robust}\\
Lemma~\ref{cross}, comparison of separations & \leanid{EM.Sep.compare}\\
Lemma~\ref{none}, exclusion of eligible pairs & \leanid{EM.eleven}\\
\bottomrule
\end{tabular}
\end{center}
The dependency audit checks that the proof uses the classification for
arbitrary critical lists, the two applications of Hall's theorem and
the colour exchange in Lemma~\ref{inclusion}, and the packing outside
$N[v]$ in Lemma~\ref{none}.

\paragraph{The planar input.}
Lean proves the two facts in Appendix~\ref{planar} independently of the
redrawing argument. A parity calculation excludes $K_5$ and $K_{3,3}$
as minors of each layer. The included proof of Mader's bound then gives
at most $3n-6$ edges per layer for $n\ge3$. To exclude $K_9$, the kernel
checks a case split on the red--blue colourings of its $36$ edges.
Each branch closes by symmetry or exhibits a monochromatic forbidden
minor. The colouring theorem itself has no order bound.
The file \leanid{audit/Pentagon.lean} separately checks the three
contractions in Appendix~\ref{planar}.2.

\paragraph{Reproducing the verification.}
Use Linux with \leanid{elan}, Git, Bash, Python~3.10 or later and
\leanid{sha256sum}. In the \leanid{EarthMoonRevised} directory of a
fresh extraction, run
\begin{center}
\leanid{bash verify.sh}
\end{center}
The script checks the file hashes and fetches the pinned dependencies.
It builds and audits all $59$ project modules with Lean~4.34.1.
The command \mbox{\leanid{leanchecker -v --fresh EarthMoon}} replays
the proofs in a fresh kernel environment. The script then checks the
supplementary statements. The final Python check of the case split
supplies no premise to Lean.

The recorded run in \leanid{audit/summary.txt} reports
\leanid{Fresh kernel replay passed.} The only axioms listed for the
main theorem are \leanid{propext}, \leanid{Classical.choice} and
\leanid{Quot.sound}. No graph-theoretic conjecture is assumed.

\smallskip\noindent
\href{https://doi.org/10.5281/zenodo.25842339}{The necessary files are available at https://doi.org/10.5281/zenodo.25842339.}
\endgroup

\phantomsection
\pdfbookmark[1]{References}{references}
\begingroup
\urlstyle{same}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\textcolor{ink}{\nolinkurl{doi:#1}}}}}

\endgroup

\appendix
\section{The planar input}\label{planar}

Use polygonal drawings on the sphere, with any face as the outside
face. Recall why a cycle separates its sides. In the plane the parity
of the number of crossings of a generic ray to infinity is locally
constant off a simple polygon. Passing a corner changes the count by
zero or two, while crossing a side changes the parity. The narrow strips
along the edges join around the corners on each side, and every point
off the polygon can be joined to such a strip by going towards a nearest
boundary point. In particular, two arcs in a disc joining alternate
boundary points must meet, as one sees by closing an arc along the
boundary.

\paragraph{Edge counts.}
For a connected plane graph we have $n-m+f=2$. Deleting an edge on a
cycle merges two faces by separation, and successive deletions leave
a tree with $n-1$ edges and one face. In a simple connected plane
graph on $n\ge3$ vertices the facial boundary lengths sum to $2m$ and
are at least three, or at least four in the bipartite case. Hence
$m\le3n-6$, or $m\le2n-4$, respectively. Joining components in the
plane gives the first bound in general. It follows that every biplanar
graph satisfies \eqref{sparse}. It also follows that neither $K_5$ nor
$K_{3,3}$ can be obtained from a plane graph by deletions and edge
contractions, since shrinking an edge preserves planarity.

\paragraph{Excluding the nine-clique.}
We use the pentagon argument of A.~Biniaz~\cite{Biniaz}. Suppose the
edges of $K_9$ are partitioned into red and blue plane graphs with
separate drawings. Transfer blue edges to the red graph whenever
possible until red is an edge-maximal plane graph. This is a
triangulation. Indeed, maximality gives connectivity and excludes a
cutvertex, since consecutive neighbours in different components after
its deletion could be joined around it. Each face is therefore bounded
by a cycle. On a longer face, the two diagonals between alternate
vertices of four successive corners cannot both lie on the other side
of that cycle, so an edge could be added.

\subsection{Reduction to a pentagon}

Red has $21$ edges by Euler's formula, so some vertex $r$ has red
degree $k\ge5$. Delete $r$ from both drawings. Its red neighbours in cyclic order form
a simple $k$-cycle bounding the face vacated by $r$. Take this as the outer face, so
the red drawing lies in a closed disc. Every vertex off the boundary was a blue
neighbour of $r$, so all such vertices are incident with a common blue face $f$. An
isolated vertex in the closure of a face counts as incident with it.

While $k>5$, the blue graph on the remaining eight vertices has at least $28-18=10$
edges and hence a cycle. Every face of a drawing containing a cycle is incident with
at least three distinct vertices. Indeed, erase bridges and isolated vertices. This
preserves the faces and can only reduce the sets of incident vertices. Each remaining
face has a boundary walk of length at least three without repeated edges. Thus $f$ is
incident with a boundary vertex $s$ of the red disc, since fewer than three vertices
are off its boundary. Join the two red boundary neighbours of $s$ by an arc just
outside the disc, bypassing $s$. If their edge is red, reroute it, and if blue,
transfer it to red. The enlarged disc has boundary length $k-1$, with $s$ now inside.
Deleting a blue edge can only merge faces or leave the face unchanged, so the blue
face containing the old $f$ is still incident with all the interior vertices.

At length five there are three interior vertices. Transfer any red edges among them to
blue. This is possible successively in the common face. If a new edge splits that
face, both new faces are incident with its two ends and at least one is incident with
the third vertex. The red drawing now has a pentagonal boundary and three independent
interior vertices, and its blue complement is planar.

\subsection{The three possible sets of diagonals}

Label the pentagon corners $1,2,3,4,5$ in order. Maximise the number of red diagonals
by transferring blue edges between corners, allowing the red interior to be redrawn.
The red diagonals divide the disc into polygonal cells. Each interior vertex sees only
corners of its cell in red.

In a cell of length at least four some interior vertex sees every corner in red.
Indeed, if an interior vertex has two nonconsecutive corner neighbours but misses a
corner, take two successive neighbours around it bounding a gap with a missed corner
and with nonconsecutive ends. Such a gap exists since the spokes are in the cyclic
order of their ends. One can draw a diagonal close to the two spokes on the side of
the gap. If no interior vertex has nonconsecutive neighbours, all can be placed close
to sides of the cell with their at most two incident spokes, again leaving room for a
diagonal. Both possibilities contradict maximality. The spokes of a vertex seeing
every corner divide the cell into triangles, so every other interior vertex of that
cell sees at most two consecutive corners.

Write $u,v,w$ for the three interior vertices. Choose the numbering in each case as
below. The edges $24$ and $35$ are blue. Contract them in blue to vertices $A$ and
$B$, respectively. An interior vertex is adjacent to $A$ in blue if it misses at least
one of $2,4$ in red, and similarly for $B$.

\begin{center}
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\foreach \s/\shift in {0/0,1/4.95,2/9.9}{
  \begin{scope}[xshift=\shift cm]
  \foreach \i in {1,...,5}{
    \coordinate (P\i) at ({90-72*(\i-1)}:1.28);
    \node at ({90-72*(\i-1)}:1.6) {$\i$};
  }
  \draw[rust,thick] (P1)--(P2)--(P3)--(P4)--(P5)--cycle;
  \ifcase\s
    \coordinate (V) at (0,0);
    \foreach \i in {1,...,5} \draw[rust] (V)--(P\i);
    \fill[rust] (V) circle (1.7pt) node[above right=1pt,black] {$v$};
    \node at (0,-1.92) {No diagonal};
  \or
    \draw[rust,thick] (P2)--(P5);
    \coordinate (V) at (0,-.31);
    \foreach \i in {2,...,5} \draw[rust] (V)--(P\i);
    \fill[rust] (V) circle (1.7pt) node[above=1pt,black] {$v$};
    \node at (0,-1.92) {Diagonal $25$};
  \or
    \draw[rust,thick] (P3)--(P1)--(P4);
    \node at (0,-1.92) {Diagonals $13,14$};
  \fi
  \foreach \i in {1,...,5} \fill[rust] (P\i) circle (1.75pt);
  \end{scope}
}
\end{tikzpicture}
\par\smallskip
\parbox{.87\linewidth}{\small\emph{The red drawing.}
Only the boundary, the diagonals and the spokes forced by a cell of
length at least four are shown. In the blue graph contract $24$ and
$35$ in all three cases.}
\end{center}

\step{No red diagonal.}
Let $v$ see all five corners in red. Each of $u,w$ sees at most two consecutive
corners. Choose the numbering so that corner $1$ is missed by both. Now $u,w,1,A,B$
form a blue $K_5$. In particular $A,B$ are adjacent via $25$, and $1$ sees them via
$14,13$.

\step{One red diagonal.}
Number it $25$. Let $v$ see all four corners of the quadrilateral $2345$. Each of
$u,w$ lies either in the triangle $125$ or in a triangular sector of the
quadrilateral. Thus neither sees both $2,4$ or both $3,5$ in red. The triples
$\{u,w,1\}$ and $\{v,A,B\}$ give a blue $K_{3,3}$. In particular $1v$ is blue because
the red diagonal separates its ends.

\step{Two red diagonals.}
They share a corner, so number them $13,14$. The cells are $123,134,145$. None
contains both $2,4$ or both $3,5$. Consequently $u,v,w,A,B$ form a blue $K_5$, with
$25$ again supplying the edge $AB$.

There cannot be three noncrossing diagonals in a pentagon. All cases
contradict planarity of blue. Thus every biplanar graph belongs to
$\calC$, as required. \hfill$\square$

\end{document}